\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert_2}
\newcommand{\dto}{\xrightarrow{\mathrm{d}}}

\title{Variance and Gaussian fluctuations of distinct fringe subtrees
in random plane trees}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let \(D_n\) count the distinct fringe subtrees of a uniformly random
plane tree with \(n\) vertices, with isomorphisms preserving the root
and the order of the children. We prove that
\(\Var(D_n)\sim (2/\pi-1/2)n\) and that
\((D_n-\E D_n)/\sqrt n\) converges in distribution to a centered
normal law with variance \(2/\pi-1/2\).
The same conclusions hold for the number of nodes in the minimal
directed acyclic graph obtained by sharing identical subtrees.
We compare \(D_n\) with the number \(X_n\) of vertices whose fringe
subtrees have more than \(\lfloor\log_4 n\rfloor\) vertices.
Conditional occupancy estimates give \(\Var(D_n-X_n)=O(n/\log n)\).
A uniform coefficient estimate for the generating function of \(X_n\)
then yields the limiting variance and the normal law.
\end{abstract}

\section{Introduction}

A \emph{plane tree} is a finite nonempty rooted tree in which the
children of each vertex form an ordered list. We regard two such trees
as equal in shape if there is a root-preserving isomorphism that
preserves the order of the children at every vertex. For a vertex \(x\)
of a plane tree \(T\), the \emph{fringe subtree} \(T_x\) consists of
\(x\) and all its descendants, with root \(x\) and the inherited orders.
Write \(|T|\) for the number of vertices of \(T\).

Let \(T_n\) be uniform on the set \(\mathcal{T}_n\) of plane tree shapes of
size \(n\). Our object of study is
\[
  D_n=\bigl|\{(T_n)_x:x\in V(T_n)\}\bigr|,
\]
where the set contains one representative of each shape, including
the shape of \(T_n\) itself. This statistic has a direct interpretation
in tree compression. Identify vertices with identical fringe subtrees
and retain at each resulting node the ordered list of references to
its children. Each reference leads to a strictly smaller subtree, so
the resulting graph is acyclic. Its \(D_n\) nodes give a minimal
representation of this kind, since each node unfolds to just one shape.

For uniformly random unranked ordered trees with labels from a finite
alphabet, Bousquet-M\'elou, Lohrey, Maneth and Noeth~\cite{BLMN15}
studied the average number of nodes in this graph. The one-letter
case gives the leading asymptotic for \(\E D_n\).
Seelbach Benkner and Wagner~\cite[Corollary~1]{SBW22} proved, as part
of a study of several random tree models, that
\begin{equation}\label{eq:first}
  \E D_n \sim \sqrt{\frac{\log 4}{\pi}}\,\frac{n}{\sqrt{\log n}},
  \qquad
  \frac{D_n}{\E D_n}\xrightarrow{\mathrm{p}}1 .
\end{equation}
Here and below, \(\log\) without a subscript denotes the natural
logarithm. Seelbach Benkner~\cite[Section~4.7]{SB23} asked for the
variance even in the uniform plane tree model. Our main result
determines its leading term and the limiting distribution on the
corresponding scale.

\begin{theorem}\label{thm:main}
For a uniformly random plane tree with \(n\) vertices, put
\(v=2/\pi-1/2\). As \(n\to\infty\),
\[
  \Var(D_n)\sim vn,
  \qquad
  \frac{D_n-\E D_n}{\sqrt n}\dto \mathcal{N}(0,v).
\]
\end{theorem}

By~\eqref{eq:first} and Theorem~\ref{thm:main}, the standard deviation
is of order \(\sqrt{\log n/n}\) times the mean.
To see why occurrence counts alone do not immediately yield this
scale, let \(M_\tau\) be the number of occurrences
of shape \(\tau\). Then \(D_n=\sum_\tau \mathbf{1}_{\{M_\tau>0\}}\),
so the contribution of a shape depends on whether it occurs at all.
Janson~\cite{Janson16} proved central limit theorems for additive
functionals of conditioned Galton--Watson trees, including joint
normality for counts of finitely many fixed fringe shapes. This model
includes \(T_n\), since the offspring probabilities \(p_j=2^{-j-1}\),
\(j\ge0\), give every tree in \(\mathcal{T}_n\) probability \(2^{-(2n-1)}\)
before conditioning. Berzunza Ojeda, Holmgren and
Janson~\cite{BHOJ25,BHOJ26} studied occurrence counts in trees with
prescribed vertex degrees, including counts for a growing target
tree, degree statistic or size. For \(D_n\), a limit theorem must
account for repeated occurrences across a growing collection of
shapes.

\subsection*{Outline of the proof}

Write \(N_k\) for the number of vertices of \(T_n\) with fringe size
\(k\), and \(D_k^*\) for the number of distinct shapes among these
\(N_k\) subtrees. Both variables depend on \(n\), and both vanish for
\(k>n\). Put
\begin{equation}\label{eq:cutoff}
  m=\lfloor\log_4 n\rfloor,\qquad
  X_n=\sum_{k>m} N_k .
\end{equation}
For \(k\le n/2\), the expected number of occurrences of any given
shape of size \(k\) is of order \(n4^{-k}\). This suggests counting
all occurrences above \(m\) and treating the distinct shapes at or below
the cutoff separately. The exact error is
\begin{equation}\label{eq:decomposition}
  D_n-X_n=\sum_{k\le m} D_k^*-\sum_{k>m}(N_k-D_k^*).
\end{equation}
In Section~\ref{sec:approx} we show that
\(\Var(D_n-X_n)=O(n/m)\) by estimating the two sums after centering.
The centering is essential. Along \(n=4^m\) we show that the mean
difference is at least a positive constant times \(n/m^{3/2}\).

The advantage of \(X_n\) is that each vertex contributes according
only to its fringe size. In Section~\ref{sec:gf} we obtain a quadratic
equation for its generating function and estimate its coefficients
uniformly as \(m\) grows. In Section~\ref{sec:limit} we compute the
first two derivatives of the logarithm of the dominant singularity
and deduce the limit laws for \(X_n\). The approximation
in~\eqref{eq:decomposition} then gives Theorem~\ref{thm:main}.

\section{A centered approximation by a count of vertices}\label{sec:approx}

\subsection{Occurrences of a given size}

Let \(a_j=|\mathcal{T}_j|\) for \(j\ge1\). Decomposing a plane tree into its
root and the ordered list of its child subtrees gives
\[
  A(z)=\sum_{j\ge1}a_jz^j=\frac{z}{1-A(z)}
      =\frac{1-\sqrt{1-4z}}2 ,
\]
where \(A(0)=0\) selects the solution. Put
\(b_j=\binom{2j}{j}\) and \(c_j=4^{-j}b_j\) for \(j\ge0\).
The binomial expansion gives, for \(j\ge1\),
\begin{equation}\label{eq:catalan}
  a_j=\frac{b_{j-1}}{j}=\frac{b_j}{2(2j-1)},
  \qquad \frac{c_j}{c_{j-1}}=\frac{2j-1}{2j}.
\end{equation}
By Stirling's formula, \(c_j\sim 1/\sqrt{\pi j}\) and
\(a_j\asymp 4^j j^{-3/2}\). We use \(\asymp\) for two-sided bounds
by positive absolute constant multiples and \(C\) for an absolute
constant that may change from line to line.

\begin{lemma}\label{lem:moments}
For \(1\le k\le n/2\),
\[
  \mu_k:=\E N_k=(2n-1)a_k4^{-k}\frac{c_{n-k}}{c_n}
                \asymp n k^{-3/2},
  \qquad \Var(N_k)\le\mu_k .
\]
\end{lemma}

\begin{proof}
Write \(N_k(T)\) for the corresponding count in a tree \(T\), and
let \(F(z,u)=\sum_T z^{|T|}u^{N_k(T)}\), where the sum runs over
all plane tree shapes. A tree of size \(k\) has no proper fringe
subtree of size \(k\). Thus the correction for marking its root is
\(B=(u-1)a_kz^k\), and
\[
  F=\frac{z}{1-F}+B
   =\frac{1+B-\sqrt{(1-B)^2-4z}}2 .
\]
Differentiating at \(u=1\) yields
\begin{align*}
  F_u(z,1)&=\frac{a_k z^k}{2}\bigl(1+(1-4z)^{-1/2}\bigr),\\
  F_{uu}(z,1)&=2a_k^2 z^{2k+1}(1-4z)^{-3/2}.
\end{align*}
Since \((1-4z)^{-1/2}=\sum_{j\ge0}b_jz^j\) has derivative
\(2(1-4z)^{-3/2}\), we obtain for \(n\ge2k\)
\[
  \mu_k=\frac{a_k b_{n-k}}{2a_n},\qquad
  \E[N_k(N_k-1)]=\frac{a_k^2(n-2k)b_{n-2k}}{a_n}.
\]
The second expression is zero when \(n=2k\).
Substitution of~\eqref{eq:catalan} gives the stated formula for
\(\mu_k\), with \(c_{n-k}/c_n\asymp1\) uniformly in this range.
Moreover,
\begin{equation}\label{eq:factorial}
  \frac{\E[N_k(N_k-1)]}{\mu_k^2}
  =\frac{2}{2n-1}
    \frac{(n-2k)c_{n-2k}}{c_{n-k}}\frac{c_n}{c_{n-k}}
  \le \frac{2(n-k)}{2n-1}\le1 .
\end{equation}
Indeed, \(c_j\) decreases and \(j c_j\) increases from zero, since
\(j c_j=(j-1/2)c_{j-1}\) for \(j\ge1\). The variance bound follows.
\end{proof}

\subsection{Conditional occupancy}

We use the conditional independence at a fixed size that also appears
in the proof of Lemma~2 of Seelbach Benkner and Wagner~\cite{SBW22}.
We include the counting argument to specify the conditioning.

\begin{lemma}\label{lem:prune}
For every \(k\ge1\), \(N_k\le\lfloor n/k\rfloor\). Conditional on
\(N_k=r\) whenever this event has positive probability, the size-\(k\)
fringe trees in preorder are independent and uniform on \(\mathcal{T}_k\).
\end{lemma}

\begin{proof}
Two fringe subtrees are disjoint or one contains the other. Strict
containment forces different sizes, so occurrences of size \(k\) are
disjoint. This proves the bound. Replace each such occurrence by a
marked leaf, distinguishing the marks from ordinary leaves. Fix a
resulting tree with \(r\) marks. At the marks in preorder, visiting
the root first and child subtrees from left to right, insert any
ordered \(r\)-tuple from \(\mathcal{T}_k^r\).

Every vertex outside the inserted trees now has the same fringe
size as in the original tree, because each replacement has size
\(k\). No proper descendant of an inserted root can have fringe size
\(k\). Thus the marked positions are exactly the roots of all
size-\(k\) occurrences. Pruning recovers the marked tree and the tuple
uniquely, since sequences of child indices specify the positions.
Each marked tree therefore admits exactly \(a_k^r\) equiprobable
fillings. The conditional product law is the same for every marked
tree, so it persists on conditioning only on \(r\).
\end{proof}

For the next lemma, let \(O_r\) be the number of occupied boxes after
\(r\) independent uniform draws from \(a\ge1\) boxes. Extend
\(g(r)=\E O_r\) by linear interpolation on \([0,\infty)\), and let
\(h(x)=x-g(x)\).

\begin{lemma}\label{lem:boxes}
For every integer \(r\ge0\),
\begin{equation}\label{eq:boxvar}
  \Var(O_r)\le\min\left\{a,\frac{r(r-1)}{2a}\right\}.
\end{equation}
For \(\mu>0\) and \(x\ge0\),
\begin{equation}\label{eq:g}
  |g(x)-g(\mu)|\le \frac{a}{\mu}|x-\mu|.
\end{equation}
On \([0,R]\), for any nonnegative integer \(R\), the function \(h\)
is Lipschitz with constant \(\min\{1,R/a\}\).
\end{lemma}

\begin{proof}
Conditional on \(O_r\), the increment \(O_{r+1}-O_r\) is Bernoulli
with parameter \(1-O_r/a\). Hence
\(g(r+1)-g(r)=1-g(r)/a\). These slopes are nonnegative and
nonincreasing, so \(g\) is nondecreasing and concave. Since
\(g(0)=0\), the ratio \(g(x)/x\) is nonincreasing for \(x>0\).
For \(x\le\mu\) this gives \(g(x)\ge xg(\mu)/\mu\), and for
\(x\ge\mu\) the inequality reverses. Monotonicity and \(g(\mu)\le a\)
give~\eqref{eq:g}. The slopes of \(h\) are \(g(r)/a\), and
\(g(r)\le\min\{r,a\}\), proving the Lipschitz bound.

With \(V_r=\Var(O_r)\), the law of total variance gives
\[
  V_{r+1}=(1-1/a)^2V_r+
             \E\bigl[(1-O_r/a)O_r/a\bigr].
\]
The expectation is bounded by both \(1\) and \(r/a\). Starting at
\(V_0=0\), the first bound gives
\(V_r\le 1/(1-(1-1/a)^2)\le a\) by geometric summation.
The second gives \(V_r\le\sum_{j=0}^{r-1}j/a=r(r-1)/(2a)\).
\end{proof}

\subsection{Bounds for the two sums}

\begin{proposition}\label{prop:approx}
For \(m\) and \(X_n\) as in~\eqref{eq:cutoff},
\[
  \Var(D_n-X_n)=O(n/m).
\]
\end{proposition}

\begin{proof}
Take \(n\) large enough that \(1\le m\le n/2\). For each \(k\le n/2\)
write \(a=a_k\), \(\mu=\mu_k\), \(R=\lfloor n/k\rfloor\), so that
\(0<\mu\le R\). By Lemma~\ref{lem:prune}, conditional on \(N_k=r\)
the variable \(D_k^*\) has the law of \(O_r\).
We use \(\Var(Z)\le\E[(Z-d)^2]\) for any constant \(d\).

\smallskip
\noindent\emph{Sizes at most \(m\).}
Since \(c_{n-k}\ge c_n\), Lemma~\ref{lem:moments} gives
\(\mu/a\ge(2n-1)4^{-k}\ge1\). Applying total variance and
Lemma~\ref{lem:boxes}, we find
\begin{align*}
  \Var(D_k^*)
  &\le a+\Var(g(N_k))\\
  &\le a+\E\bigl[(g(N_k)-g(\mu))^2\bigr]\\
  &\le a+(a/\mu)^2\Var(N_k)
   \le a+a^2/\mu\le2a .
\end{align*}
Since \(a_1=a_2=1\) and \(a_{j+1}/a_j=(4j-2)/(j+1)\ge2\) for
\(j\ge2\), geometric summation yields
\begin{equation}\label{eq:small}
  \sum_{k\le m}\sqrt{\Var(D_k^*)}
  \le C\sqrt{a_m}\le C\sqrt n\,m^{-3/4}.
\end{equation}

\smallskip
\noindent\emph{Sizes greater than \(m\).}
For \(m<k\le n/2\), set \(L=\min\{1,R/a\}\). Conditional on
\(N_k=r\), the excess count \(N_k-D_k^*\) has mean \(h(r)\) and
variance \(\Var(O_r)\). Using the second bound in~\eqref{eq:boxvar}
and the Lipschitz bound for \(h\), we obtain
\begin{align*}
  \Var(N_k-D_k^*)
  &\le \frac{\E[N_k(N_k-1)]}{2a}
       +\E\bigl[(h(N_k)-h(\mu))^2\bigr]\\
  &\le \frac{R\mu}{2a}+L^2\Var(N_k)
   \le \frac{3R\mu}{2a}
   \le C\frac{n^2}{k4^k}.
\end{align*}
Here \(L^2\le R/a\), and the last inequality uses
Lemma~\ref{lem:moments} and \(a_k\asymp4^k k^{-3/2}\).
If \(k>n/2\), then \(N_k\le1\) and there is no excess. Thus
\begin{equation}\label{eq:large}
  \sum_{k>m}\sqrt{\Var(N_k-D_k^*)}
  \le C n\sum_{k>m}\frac{2^{-k}}{\sqrt k}
  \le C\frac{n2^{-m}}{\sqrt m}\le C\sqrt{n/m},
\end{equation}
where the last step uses \(n<4^{m+1}\).
Applying the triangle inequality in \(L^2\) to the centered terms
in~\eqref{eq:decomposition} bounds \(\sqrt{\Var(D_n-X_n)}\) by
the sum of the left sides of~\eqref{eq:small} and~\eqref{eq:large}.
Squaring proves the claim without any assumption on dependence
between sizes.
\end{proof}

\begin{remark}[The size of the centering correction]\label{rem:center}
Along \(n=4^m\) we have
\[
  \liminf_{m\to\infty}\frac{\E[D_n-X_n]}{a_m}
     \ge 1-e^{-2}-\frac23>0 .
\]
Indeed, \(\mu_m/a_m\to2\) and \(\Var(N_m)\le\mu_m\), so
\(N_m/a_m\to2\) in probability. By conditional occupancy,
\[
  \frac{\E D_m^*}{a_m}
    =1-\E\bigl[(1-1/a_m)^{N_m}\bigr]\longrightarrow 1-e^{-2},
\]
since the random power is bounded and converges in probability to
\(e^{-2}\). For larger sizes the number of excess occurrences is
bounded by the number of equal pairs. Thus for \(m<k\le n/2\),
Lemma~\ref{lem:prune} and~\eqref{eq:factorial} give
\[
  \frac{\E[N_k-D_k^*]}{a_m}
   \le \frac{\mu_k^2}{2a_k a_m}
   =\frac{a_k}{2a_m}
      \left((2n-1)4^{-k}\frac{c_{n-k}}{c_n}\right)^2 .
\]
For \(k=m+j\) and fixed \(j\ge1\), the right side tends to
\(2\cdot4^{-j}\), since \(a_{m+j}/a_m\to4^j\).
It is bounded by \(C4^{-j}\) uniformly in the indicated range,
as \(a_{m+j}/a_m\le4^j\) and \(c_{n-k}/c_n\) is bounded.
The remaining sizes have zero excess. Summing by dominated
convergence gives an upper limit of at most
\(\sum_{j\ge1}2\cdot4^{-j}=2/3\) for the normalized expected
excess. The claim follows from~\eqref{eq:decomposition} by keeping
only size \(m\) in the first sum. Here \(a_m\asymp n/m^{3/2}\),
which grows faster than \(\sqrt n\).
\end{remark}

\section{A uniform coefficient estimate for the cutoff count}\label{sec:gf}

\subsection{The generating function}

First fix an integer \(m\ge1\). Let \(X^{(m)}(T)\) count the vertices
\(x\) of \(T\) for which \(|T_x|>m\), and put
\[
  Y_m(z,u)=\sum_T z^{|T|}u^{X^{(m)}(T)},\qquad
  P_m(z)=\sum_{j=1}^m a_j z^j .
\]
The term \(uz/(1-Y_m)\) marks the root of every tree. When the whole
tree has size at most \(m\), none of its child subtrees contains a
marked vertex, so these trees contribute \(uP_m\) to this term.
Replacing their contribution by \(P_m\) gives
\[
  Y_m=\frac{uz}{1-Y_m}+(1-u)P_m(z).
\]
Set \(u=e^s\) with \(s\) complex, rescale by \(w=4z\), and write
\begin{equation}\label{eq:disc}
  Q(w)=P_m(w/4),\qquad
  F_m(w,s)=\bigl(1+(e^s-1)Q(w)\bigr)^2-e^s w .
\end{equation}
The quadratic solution with constant term zero is
\[
  Y_m(w/4,e^s)=
  \frac{1-(e^s-1)Q(w)-\sqrt{F_m(w,s)}}{2},
\]
where the square root is one at \(w=0\). For \(n>m\) the polynomial
outside the square root makes no contribution to the coefficient
of \(w^n\). At \(s=0\) the discriminant is \(1-w\), so division
by the unmarked coefficient cancels the factor \(4^{-n}\) and gives
\begin{equation}\label{eq:mgf}
  \E e^{s X^{(m)}(T_n)}
  =\frac{[w^n]\sqrt{F_m(w,s)}}{[w^n]\sqrt{1-w}} .
\end{equation}

The values needed at \(w=1\) are
\begin{equation}\label{eq:q}
  q:=Q(1)=\frac{1-c_m}{2},\qquad Q'(1)=\frac{m c_m}{2}.
\end{equation}
Indeed, by~\eqref{eq:catalan},
\[
  a_j4^{-j}=\frac{c_{j-1}}{4j}=\frac{c_{j-1}-c_j}{2},
  \qquad
  j c_j-(j-1)c_{j-1}=\frac{c_{j-1}}2 .
\]
Summing the first identity gives \(q\), and summing the second gives
\(Q'(1)=\frac14\sum_{j=1}^m c_{j-1}=m c_m/2\).

\subsection{The moving zero of the discriminant}

We now take \(m=\lfloor\log_4 n\rfloor\) again. The degree of \(Q\)
grows with \(n\), but \(Q\) remains uniformly bounded on a disk of
radius \(1+1/m\). This allows us to isolate one square root on that
disk and estimate its coefficient by convolution.

\begin{lemma}\label{lem:uniform}
For all sufficiently large \(n\) and \(|s|\le m^{-2}\), the
polynomial \(F_m(\cdot,s)\) has exactly one zero \(\rho(s)\) in
\(|w|\le 1+1/m\). This zero is simple and analytic in \(s\) on a
neighborhood of the parameter disk, with \(\rho(0)=1\) and
\(\rho(s)=1+O(|s|)\). Uniformly for complex \(|s|\le m^{-2}\),
\begin{equation}\label{eq:uniform}
  \E e^{sX_n}=\rho(s)^{-n}\bigl(1+O(1/m)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Put \(R=1+1/m\). Positivity of the coefficients and~\eqref{eq:q}
give \(|Q(w)|\le R^m Q(1)\le e/2\) for \(|w|\le R\).
Thus, by~\eqref{eq:disc}, on this disk and for \(|s|\le 2m^{-2}\),
\[
  F_m(w,s)=1-w+E(w,s),\qquad |E(w,s)|\le C|s|.
\]
On \(|w|=R\), we have \(|1-w|\ge1/m>2C m^{-2}\) for large \(m\).
Rouch\'e's theorem gives exactly one zero counted with multiplicity
in the interior and none on the circle. The zero is simple. The local
analytic roots given by the implicit function theorem agree by
uniqueness, and \(\rho(s)-1=E(\rho(s),s)\) gives the displacement
bound.

For the rest of the proof assume \(|s|\le m^{-2}\) and abbreviate
\(\rho=\rho(s)\). Remove the zero by writing
\[
  H(w,s)=\frac{F_m(w,s)}{1-w/\rho},
\]
with the removable value at \(\rho\). For fixed \(s\), this is a
polynomial in \(w\). On \(|w|=R\),
\[
  |1-w/\rho|\ge\frac{R-|\rho|}{|\rho|}\ge\frac{1}{3m},
  \qquad
  |F_m(w,s)-(1-w/\rho)|\le C|s| .
\]
The maximum modulus principle applied to \(H-1\) now gives
\[
  \sup_{|w|\le R}|H(w,s)-1|\le C m|s|\le C/m .
\]
Hence \(G(w,s)=\sqrt{H(w,s)}\), with the branch near one, is
analytic on a neighborhood of the closed \(w\)-disk and satisfies
\(G=1+O(1/m)\) uniformly on \(|w|\le R\). Since \(H(0,s)=1\), the Taylor
series at zero factorizes as
\[
  \sqrt{F_m(w,s)}=G(w,s)(1-w/\rho)^{1/2}.
\]

To estimate the coefficient, put
\(B(x)=G(\rho x,s)=\sum_{j\ge0}\beta_j x^j\) and \(r=1+1/(2m)\).
Since \(|\rho|r\le R\) for large \(m\), Cauchy's estimate gives
\(|\beta_j|\le 2r^{-j}\). Write \(f_i=[x^i](1-x)^{1/2}\).
Then \(f_0=1\) and \(f_i=-c_i/(2i-1)\) for \(i\ge1\), by the
formula for \(A\). In particular \(|f_n|\asymp n^{-3/2}\).
For \(0\le j\le n/2\) and \(n\ge4\),
\[
  \frac{f_{n-j}}{f_n}
  =\prod_{\ell=n-j+1}^{n}\frac{2\ell}{2\ell-3}
  =1+O(j/n).
\]
In fact the logarithm of this product is between zero and
\(\sum_{\ell=n-j+1}^n 3/(2\ell-3)\le Cj/n\), which is bounded on
this range. For \(n/2<j\le n\), we use
\(|f_{n-j}/f_n|\le C n^{3/2}\), valid also at \(j=n\).

Substituting \(w=\rho x\) in the Taylor series and splitting the
convolution at \(n/2\) yields
\begin{align*}
  \left|\rho^n\frac{[w^n]\sqrt{F_m(w,s)}}{f_n}-B(1)\right|
  &=\left|\sum_{j=0}^n\beta_j\frac{f_{n-j}}{f_n}
             -\sum_{j\ge0}\beta_j\right|\\
  &\le \frac Cn\sum_{j\ge0} j r^{-j}
       +C n^{3/2}\sum_{j>n/2}r^{-j}\\
  &\le C\frac{m^2}{n}
       +C n^{3/2}m\exp\bigl(-n/(8m)\bigr).
\end{align*}
The last step uses geometric summation and \(\log r\ge1/(4m)\).
Both terms are \(o(1/m)\) for the chosen \(m\). Since
\(B(1)=G(\rho,s)=1+O(1/m)\), equation~\eqref{eq:mgf} proves
\eqref{eq:uniform}.
\end{proof}

\section{The limiting variance and normal law}\label{sec:limit}

\begin{proposition}\label{prop:cutoff}
For \(X_n\) as in~\eqref{eq:cutoff} and \(v=2/\pi-1/2\),
\[
  \E X_n=nc_m+o(\sqrt n),\qquad
  \frac{\Var(X_n)}n\longrightarrow v,\qquad
  \frac{X_n-\E X_n}{\sqrt n}\dto\mathcal N(0,v).
\]
\end{proposition}

\begin{proof}
Let \(L_m(s)=-\log\rho(s)\), taking the analytic logarithm near one
with \(\log 1=0\). Lemma~\ref{lem:uniform} gives \(L_m(0)=0\) and
\(\sup_{|s|\le m^{-2}}|L_m(s)|\le C m^{-2}\).
By the root equation~\eqref{eq:disc},
\[
  L_m(s)=s-2\log U(s),\qquad
  U(s)=1+(e^s-1)Q(\rho(s)).
\]
Here \(U(s)\) stays near one, and the identity of logarithms follows
by continuity from zero. Since \(U(0)=1\) and \(U'(0)=q\),
equation~\eqref{eq:q} gives
\[
  L_m'(0)=1-2q=c_m,\qquad \rho'(0)=-c_m .
\]
Differentiating again, we obtain
\(U''(0)=q+2Q'(1)\rho'(0)=q-2c_m Q'(1)\). Hence
\begin{align}
  v_m:=L_m''(0)
    &=-2\bigl(q-2c_m Q'(1)-q^2\bigr)\notag\\
    &=\left(2m+\tfrac12\right)c_m^2-\tfrac12
      \longrightarrow \frac{2}{\pi}-\frac12=v ,
      \label{eq:variance}
\end{align}
because \(m c_m^2\to1/\pi\).

Cauchy's coefficient estimates on \(|s|=m^{-2}\) give, for
\(|s|\le 1/(2m^2)\),
\begin{equation}\label{eq:taylor}
  L_m(s)=c_m s+\tfrac12 v_m s^2+O(m^4|s|^3).
\end{equation}
Indeed, the sum of the absolute values of the terms of degree at
least three is bounded by
\(C m^{-2}\sum_{j\ge3}(m^2|s|)^j\).
Fix \(K>0\). For all complex \(|t|\le K\), the point \(s=t/\sqrt n\)
lies in the smaller disk for large \(n\). With
\(Z_n=(X_n-nc_m)/\sqrt n\), equations~\eqref{eq:uniform}
and~\eqref{eq:taylor} give
\begin{align*}
  \E e^{tZ_n}
   &=\exp\bigl(nL_m(t/\sqrt n)-tc_m\sqrt n\bigr)
       \bigl(1+O(1/m)\bigr)\\
   &=\exp\left(\tfrac12 v_m t^2+
       O\left(\frac{m^4K^3}{\sqrt n}\right)\right)
       \bigl(1+O(1/m)\bigr)
     \longrightarrow \exp(vt^2/2).
\end{align*}
The convergence is uniform on \(|t|\le K\) by~\eqref{eq:variance}
and \(m=O(\log n)\).

These transforms are entire functions, since \(X_n\) has finite
support. Cauchy's formula on a fixed circle about zero thus gives
convergence of their first two derivatives at zero. In particular,
\(\E Z_n\to0\) and \(\E Z_n^2\to v\), proving the assertions about
the mean and variance. Taking \(t=iy\) for each real \(y\) gives
convergence of characteristic functions to \(\exp(-vy^2/2)\).
L\'evy's continuity theorem yields \(Z_n\dto\mathcal N(0,v)\).
Subtracting \(\E Z_n\to0\) gives the asserted centered limit.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Put
\[
  W_n=\frac{D_n-\E D_n}{\sqrt n},\qquad
  J_n=\frac{X_n-\E X_n}{\sqrt n}.
\]
Proposition~\ref{prop:approx} gives
\[
  \norm{W_n-J_n}
  =\left(\frac{\Var(D_n-X_n)}{n}\right)^{1/2}
  =O(m^{-1/2})\longrightarrow0 .
\]
By the reverse triangle inequality,
\(\bigl|\norm{W_n}-\norm{J_n}\bigr|\to0\).
Proposition~\ref{prop:cutoff} therefore gives
\(\Var(D_n)/n=\norm{W_n}^2\to v\), where \(v>0\) since \(\pi<4\).
The difference \(W_n-J_n\) also tends to zero in probability, so
Slutsky's theorem and Proposition~\ref{prop:cutoff} give
\(W_n\dto\mathcal N(0,v)\).
\end{proof}

\bibliographystyle{plain}
\bibliography{refs}

@article{BHOJ25,
  author  = {Berzunza Ojeda, Gabriel and Holmgren, Cecilia and Janson, Svante},
  title   = {Fringe trees for random trees with given vertex degrees},
  journal = {Random Structures \& Algorithms},
  year    = {2025},
  volume  = {66},
  number  = {4},
  pages   = {e70001},
  doi     = {10.1002/rsa.70001}
}

@misc{BHOJ26,
  author = {Berzunza Ojeda, Gabriel and Holmgren, Cecilia and Janson, Svante},
  title  = {Large fringe trees for random trees with given vertex degrees},
  year   = {2026},
  note   = {Preprint, \href{https://arxiv.org/abs/2604.06012}{arXiv:2604.06012}}
}

@article{BLMN15,
  author  = {Bousquet-M{\'e}lou, Mireille and Lohrey, Markus and Maneth, Sebastian and Noeth, Eric},
  title   = {{XML} compression via directed acyclic graphs},
  journal = {Theory of Computing Systems},
  year    = {2015},
  volume  = {57},
  pages   = {1322--1371},
  doi     = {10.1007/s00224-014-9544-x}
}

@article{Janson16,
  author  = {Janson, Svante},
  title   = {Asymptotic normality of fringe subtrees and additive functionals in conditioned {Galton--Watson} trees},
  journal = {Random Structures \& Algorithms},
  year    = {2016},
  volume  = {48},
  number  = {1},
  pages   = {57--101}
}

@phdthesis{SB23,
  author = {Seelbach Benkner, Louisa},
  title  = {Combinatorial and Information-Theoretic Aspects of Tree Compression},
  school = {Universit{\"a}t Siegen},
  year   = {2023},
  note   = {\href{https://d-nb.info/1309289670}{German National Library, record 1309289670}}
}

@article{SBW22,
  author  = {Seelbach Benkner, Louisa and Wagner, Stephan},
  title   = {Distinct fringe subtrees in random trees},
  journal = {Algorithmica},
  year    = {2022},
  volume  = {84},
  pages   = {3686--3728},
  doi     = {10.1007/s00453-022-01013-y}
}

\end{document}